\documentclass[11pt]{article}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp Hausdorff stability for three-dimensional lenses},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\voldef}{\Delta_V}
\newcommand{\raddef}{\Delta_r}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\conv}{conv}

\title{Sharp Hausdorff stability for three-dimensional lenses}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Among intersections of unit balls in three dimensions with prescribed
surface area, the lens minimizes both volume and inradius. We prove that
each deficit is at least $c\,d^{3/2}$, where $d$ is the Hausdorff
distance to the family of congruent minimizing lenses. The positive
constant $c$ can be chosen uniformly on compact subintervals
of the surface area range $(0,4\pi)$. The proof uses a containing lens
determined by a farthest pair of ball centers. We combine the area
and volume losses in this lens and estimate the resulting integral
along meridians through its circular rim. A third ball cutting the rim,
followed by an adjustment of the lens parameter, shows that both
exponents are optimal.
\end{abstract}

\section{Introduction}

We consider lenses in $\R^3$ formed by intersecting two unit balls.
Write $B(c,r)$ for the closed Euclidean
ball of center $c$ and radius $r$, and let $e_1,e_2,e_3$ be the coordinate
unit vectors. For $0<a<1$, put
\[
 L_a=B(ae_3,1)\cap B(-ae_3,1).
\]
Its surface area is $4\pi(1-a)$ and its inradius is $1-a$.
The two spherical caps of $\partial L_a$ meet along a circle of radius
$\sqrt{1-a^2}$. We call this circle the \emph{rim} of the lens.

A convex body is a compact convex set with nonempty interior. We write
$S(K)=\mathcal H^2(\partial K)$ for its surface area, $V(K)$ for its
volume, and $r(K)$ for the largest radius of a ball contained in $K$.
An intersection of closed unit balls with nonempty interior is a
$1$-convex body in the terminology of $\lambda$-convexity.
The reverse isoperimetric and reverse inradius inequalities for this
class assert that at fixed surface area the lens uniquely minimizes
both $V$ and $r$, up to congruence. We ask how far a body with a small
deficit can lie from every congruent copy of the minimizer.

For nonempty compact sets $E,F$, let $\dH(E,F)$ be the least
$\varepsilon\ge 0$ such that each set lies in the closed
$\varepsilon$-neighborhood of the other. Define
\[
 d_a(K)=\inf_g \dH(K,gL_a),
\]
where $g$ ranges over all Euclidean isometries. When $S(K)=S(L_a)$,
write
\[
 \voldef(K,a)=V(K)-V(L_a),\qquad
 \raddef(K,a)=r(K)-(1-a).
\]
We use $X\asymp_I Y$ to mean that $k_I Y\le X\le M_I Y$ for positive
constants $k_I,M_I$ depending only on $I$.

\begin{theorem}\label{thm:main}
Let $I=[\alpha,\beta]\subset(0,1)$ be a compact interval. There exists
$c_I>0$ such that for every $a\in I$ and every convex body
$K\subset\R^3$ representable as an intersection of closed unit balls
with $S(K)=4\pi(1-a)$, one has
\begin{equation}\label{eq:main}
 \voldef(K,a)\ge c_I d_a(K)^{3/2},\qquad
 \raddef(K,a)\ge c_I d_a(K)^{3/2}.
\end{equation}
There exists $h_I>0$ such that for every $a\in I$ and $0<h<h_I$
one can find an intersection $K_h$ of three closed unit balls with
$S(K_h)=4\pi(1-a)$ and
\begin{equation}\label{eq:sharp}
 d_a(K_h)\asymp_I h,\qquad
 \voldef(K_h,a)\asymp_I h^{3/2},\qquad
 \raddef(K_h,a)\asymp_I h^{3/2}.
\end{equation}
In particular, neither exponent in \eqref{eq:main} can be decreased,
even for a single fixed $a$.
\end{theorem}

\subsection*{Related work}
Drach and Tatarko \cite[Theorems A and B]{DTcurvature} proved the
fixed-area volume inequality in $\R^3$ and the reverse inradius
inequality in arbitrary dimension, including the equality cases.
Drach, Solanes and Tatarko \cite{DSTspace} established the unique
volume-minimizing property of the lens in three-dimensional space
forms. In the plane, Drach and Tatarko \cite{DTplane} obtained
quantitative estimates for area, the Cheeger constant and inradius.

Drach and Tatarko \cite{DTcomplete} proved the reverse isoperimetric
inequality for $\lambda$-convex bodies in all dimensions. We use two
comparisons from that work. The distribution estimate in
Lemma~\ref{lem:contacts} is \cite[Lemma~2.6]{DTcomplete} on $\sph$,
expressed in terms of the cosine of the distance to the contact
directions. The truncated radial comparison in Lemma~\ref{lem:global}
comes from \cite[Theorem~3.2 and Section~3.2]{DTcomplete}.
We give self-contained proofs in dimension three and evaluate the
truncation integrals to obtain a global bound for the volume deficit.

\subsection*{The origin of the exponent}
First consider finitely many defining balls. Their centers have a
smallest enclosing ball of radius $D$, so that $r(K)=1-D$.
The global comparison shows that small volume deficit forces $a-D$
to be small. In Section~\ref{sec:global} we show that in this regime
two defining centers are nearly antipodal in the enclosing ball.
We then move the origin to the midpoint of a farthest pair of centers.
In these coordinates the pair determines a containing lens $L_A$,
where $2A$ is the distance between the centers.

The maximum $t$ of $|q-c|^2-1$ over $q\in L_A$ and defining centers
$c$ is attained on the rim. A violation of size $t$ there produces a
radial gap of at least $t/8$ on an arc of angular length $\sqrt{2t}$.
To estimate the contribution of this arc, we multiply the area loss
by $(1-A^2)/2$ and subtract the volume removed from $L_A$.
The resulting integral has two useful terms. One
measures the radial gap with a weight vanishing at the equator. The
other measures how far the active center lies inside the sphere of
radius $A$. Along a meridian through the arc, either the gap persists
away from the equator or its decrease forces a large integral of the
second term. Lemmas~\ref{lem:cancel} and~\ref{lem:meridian} show that
the two terms together contribute at least a constant times $t$ per
longitude. Integration over the arc gives the power $3/2$.

Section~\ref{sec:finish} completes the proof of \eqref{eq:main} by
approximation. Section~\ref{sec:sharp} constructs the examples in
\eqref{eq:sharp} and uses three values of the odd part of the support
function to control the distance under arbitrary rigid motions.

\section{Lens and radial formulas}\label{sec:prelim}

We will use monotonicity of surface area under inclusion of convex
bodies. To see it, let $E\subset F$ and project onto $E$ by nearest
points. If $p,q$ are the projections of $x,y$, respectively, then
$(x-p)\cdot(q-p)\le0$ and $(y-q)\cdot(p-q)\le0$ by minimization
along segments in $E$. Hence
$|p-q|^2\le(x-y)\cdot(p-q)$, so the projection is $1$-Lipschitz.
It maps $\partial F$ onto $\partial E$. Indeed, from each point of
$\partial E$ follow an outward supporting normal ray to its last point
in $F$. This point projects back to the starting point. The claim
follows since a $1$-Lipschitz map cannot increase Hausdorff measure.

\subsection{The lens family}
For $0\le P<1$ define
\[
 B_P=1-P^2,\qquad b_P=\sqrt{B_P},\qquad
 R_P(s)=\sqrt{B_P+P^2s^2}-Ps\quad (0\le s\le1).
\]
We include $L_0=B(0,1)$. The condition $q\in L_P$ is equivalent to
$|q|^2+2P|q_3|\le B_P$. Thus the radial function in direction
$w\in\sph$ is $R_P(|w_3|)$, and $L_P\subset B(0,b_P)$.
The axial width is $2(1-P)$ and $B(0,1-P)\subset L_P$, giving
$r(L_P)=1-P$. Each boundary cap has height $1-P$ and area
$2\pi(1-P)$. Integration of the horizontal sections, of area
$\pi(1-(P+|z|)^2)$ at height $|z|\le1-P$, gives the volume. In sum,
\begin{equation}\label{eq:lens}
 S(L_P)=4\pi(1-P),\qquad
 V(L_P)=\frac{2\pi}{3}(2-3P+P^3).
\end{equation}
In particular, for $u\ge0$ and $P+u<1$,
\begin{equation}\label{eq:increment}
 \frac{V(L_P)-V(L_{P+u})}{4\pi}
 =u\left(\frac{B_P}{2}-\frac{Pu}{2}-\frac{u^2}{6}\right).
\end{equation}
On compact subintervals of $[0,1)$ the derivative $\partial_P R_P(s)$
is bounded uniformly in $s$. Comparing along rays therefore gives
Lipschitz continuity of $P\mapsto L_P$ in Hausdorff distance on each
such interval.

\subsection{Finite intersections}
Suppose $K=\bigcap_{c\in C}B(c,1)$ with $C$ finite and
$0\in\operatorname{int}K$. For $U>0$ put
\[
 H(q,U)=q+\sqrt{q^2+U},\qquad f_U(y)=\frac{2y^3}{y^2+U}.
\]
Solving the ball inequalities along rays yields the radial function
\[
 \rho(w)=\min_{c\in C}H(c\cdot w,1-|c|^2),\qquad w\in\sph.
\]
We call a minimizing center \emph{active} at $w$. Choosing the first
active center in a fixed ordering gives a Borel map $w\mapsto c(w)$,
since the radii being compared are continuous. Each radius is
$2$-Lipschitz in $w$ because $|c|<1$ and $0<H_q<2$. The same bound
holds for $\rho$.

Let $d\omega$ denote area measure on $\sph$. We have
\begin{equation}\label{eq:densities}
 V(K)=\int_{\sph}\frac{\rho^3}{3}\,d\omega,\qquad
 S(K)=\int_{\sph} f_{1-|c(w)|^2}(\rho)\,d\omega.
\end{equation}
The volume identity follows by polar integration. Ties occur on
intersections of distinct spheres, each contained in a circle or a
point. Their radial projections have area zero since $\partial K$
stays a positive distance from the origin. On a smooth patch with
outer unit normal $n=\rho w-c(w)$, the differential of radial
projection is orthogonal projection onto $w^\perp$ scaled by $1/\rho$.
Its area factor is $(n\cdot w)/\rho^2$, where
\[
 n\cdot w=\frac{\rho^2+1-|c(w)|^2}{2\rho}>0.
\]
This proves the surface area identity.

\section{Global comparison and localization}\label{sec:global}

For now let $C$ be finite and assume $S(K)=4\pi(1-a)$, $0<a<1$.
The least enclosing radius of the centers is
\[
 D=\min_{p\in\R^3}\max_{c\in C}|p-c|.
\]
The minimum exists by continuity and coercivity. As $B(p,r)\subset K$
exactly when $\max_{c\in C}|p-c|\le1-r$, we have $r(K)=1-D$.
Thus $D<1$, and $D=0$ is excluded by the area constraint.
Choose a minimizing point as origin and write
\[
 x=1-D,\qquad B=B_D,\qquad b=b_D.
\]
Throughout this section, $\Prob$ denotes normalized area measure
on $\sph$ and $\E$ denotes integration against $\Prob$.

\begin{lemma}[Contact directions]\label{lem:contacts}
There exist at most four distinct centers $-Du_i\in C$ with
$u_i\in\sph$ and $0\in\conv\{u_i\}$. For $m(w)=\max_i u_i\cdot w$,
\begin{equation}\label{eq:distribution}
 0\le m\le1,\qquad
 \Prob(m\ge s)\ge1-s\quad (0\le s\le1),\qquad
 x\le\rho(w)\le R_D(m(w)).
\end{equation}
\end{lemma}

\begin{proof}
The convex hull of the centers of norm $D$ contains zero. Otherwise
the point $p$ of this hull closest to zero satisfies
$c\cdot p\ge |p|^2>0$ for every such center. Moving the origin a small
positive multiple of $p$ would reduce all their distances while the
remaining distances stay below $D$ by finiteness. In a convex
representation of zero by more than four centers with positive
coefficients, the vectors $(c,1)\in\R^4$ are linearly dependent.
Subtract a multiple of a dependence from the coefficients until one
first reaches zero, preserving the sum and barycenter. Iteration and
division by $-D$ give the desired directions. Their convex hull
condition gives $m\ge0$. The radial bounds follow from the inscribed
ball and the selected defining balls.

For the distribution bound we give the spherical cell argument of
\cite[Lemma~2.6]{DTcomplete}. Partition $\sph$ according to the
direction $u_i$ attaining the maximum, ignoring ties of area zero.
The cell of $u_i$ lies in its closed hemisphere. On a geodesic
$w=u_i\cos\theta+v\sin\theta$, where $v$ is a unit vector orthogonal
to $u_i$, each comparison with $u_j$ reads
\[
 (1-u_j\cdot u_i)\cos\theta\ge (u_j\cdot v)\sin\theta.
\]
Hence the cell meets this ray in an interval $0\le\theta\le T$
with $T\le\pi/2$. Within this interval the integral of the spherical
area factor over $\{m\ge s\}$ is
\[
 \int_0^{\min(T,\arccos s)}\sin\theta\,d\theta
 =\min(1-\cos T,1-s)\ge(1-s)(1-\cos T).
\]
Integration in $v$ and summation over the cells prove the assertion.
\end{proof}

For any continuous, piecewise $C^1$, nonincreasing $G$ on $[0,1]$,
Lemma~\ref{lem:contacts} gives
\begin{equation}\label{eq:mean}
 \E G(m)=G(0)+\int_0^1 G'(s)\Prob(m\ge s)\,ds
 \le \int_0^1 G(s)\,ds.
\end{equation}
We next evaluate the comparison obtained by truncating the lens
radii as in \cite[Theorem~3.2 and Section~3.2]{DTcomplete}.

\begin{lemma}[Global deficit bound]\label{lem:global}
The inradius deficit $e=a-D$ satisfies $0\le e\le Dx$.
There exists $y\in[x,b]$ such that, with $\ell=B-y^2$,
\begin{equation}\label{eq:global}
 e=\frac{\ell^2}{2D(B+y^2)},\qquad
 \frac{\voldef(K,a)}{4\pi}\ge\frac{x e\ell}{6},
 \qquad \ell\ge 2e.
\end{equation}
\end{lemma}

\begin{proof}
Since $1-|c|^2\ge B$ and $f_B$ is increasing on $(0,\infty)$,
\eqref{eq:densities}, \eqref{eq:distribution} and \eqref{eq:mean} give
\begin{equation}\label{eq:chain}
 1-a\le \E f_B(\rho)
 \le \E f_B(R_D(m))\le\int_0^1 f_B(R_D(s))\,ds=x.
\end{equation}
The last equality follows by applying \eqref{eq:densities} to $L_D$,
since $|w_3|$ is uniform on $[0,1]$ under $\Prob$. Indeed, sphere
area in longitude and height is the product of their differentials.
The inscribed ball gives $1-a\ge x^2$ by area monotonicity.
Thus $0\le e=x-(1-a)\le Dx$.

For $T(s)=\min\{y,R_D(s)\}$ choose $y\in[x,b]$ so that
\begin{equation}\label{eq:matching}
 \int_0^1 f_B(T(s))\,ds=1-a.
\end{equation}
This integral varies continuously from $f_B(x)=x^2$ to $x$.
Equation~\eqref{eq:matching} uses the lens density $f_B$ even on the
part where $T=y$. It makes no assertion about the actual surface
area of the truncated body.

We claim that
\begin{equation}\label{eq:trunc}
 \frac{V(K)}{4\pi}=\E\left(\frac{\rho^3}{3}\right)
 \ge \int_0^1\frac{T(s)^3}{3}\,ds.
\end{equation}
For $z>0$ we have
\[
 f'_B(z)=\frac{2z^2(z^2+3B)}{(z^2+B)^2},\qquad
 \frac{z^2}{f'_B(z)}=\frac{(z^2+B)^2}{2(z^2+3B)}.
\]
The latter ratio increases strictly, as its derivative with respect
to $z^2$ is $(z^2+B)(z^2+5B)/(2(z^2+3B)^2)$.
With $\lambda=y^2/f'_B(y)$, the function
$J(z)=z^3/3-\lambda f_B(z)$ decreases up to $y$ and increases
thereafter. Its minimum on $[x,R_D(m)]$ is therefore attained at
$T(m)$. It follows that $J(\rho)\ge J(T(m))$. Since $J(T(s))$ is
nondecreasing in $s$, applying \eqref{eq:mean} to its negative gives
\[
 \E J(\rho)\ge\E J(T(m))\ge\int_0^1 J(T(s))\,ds.
\]
Adding $\lambda\E f_B(\rho)$ and using \eqref{eq:chain} and
\eqref{eq:matching} yields \eqref{eq:trunc}.

The radii change only on $[0,s_y]$, where $s_y=\ell/(2Dy)$.
The substitution $z=R_D(s)$ gives
\[
 s=\frac{B-z^2}{2Dz},\qquad -\frac{ds}{dz}=\frac{B+z^2}{2Dz^2}.
\]
Consequently,
\begin{align*}
 e&=\int_0^{s_y}\bigl(f_B(R_D(s))-f_B(y)\bigr)\,ds\\
  &=\frac{\ell}{2D}-\frac{\ell y^2}{D(B+y^2)}
   =\frac{\ell^2}{2D(B+y^2)},\\
 \int_0^{s_y}\frac{R_D(s)^3-y^3}{3}\,ds
  &=\int_y^b\frac{z(B+z^2)}{6D}\,dz-\frac{\ell y^2}{6D}\\
  &=\frac{\ell^2}{8D}=\frac{e(B+y^2)}4.
\end{align*}
Subtracting this last loss from the normalized volume difference
between $L_D$ and $L_a$ in \eqref{eq:increment}, we obtain from
\eqref{eq:trunc}
\begin{align*}
 \frac{\voldef(K,a)}{4\pi}
 &\ge e\left(\frac{\ell}{4}-\frac{De}{2}-\frac{e^2}{6}\right)\\
 &=e\left(\frac{\ell y^2}{2(B+y^2)}-\frac{e^2}{6}\right).
\end{align*}
Here $y^2/(B+y^2)\ge x^2/(B+x^2)=x/2$.
Since $\ell\le 2Dx$ and $B+y^2\ge2x$, the formula for $e$ gives
$e\le\ell/2$. Thus $e^2\le Dx\ell/2\le x\ell/2$, which proves
\eqref{eq:global}.
\end{proof}

\subsection{Changing the origin}
Let $2A=\diam C$. Choose any pair realizing this diameter, translate
its midpoint to the origin and rotate so that the pair is $\pm Ae_3$.
We have $K\subset L_A$ and $A\le D\le a$. Define the maximum violation
\begin{equation}\label{eq:t}
 t=\max_{c\in C,\ q\in L_A}\bigl(|q-c|^2-1\bigr).
\end{equation}
The two chosen centers show that $t\ge0$. This definition does not
require the new origin to be interior to $K$.

\begin{lemma}[Uniform localization]\label{lem:localize}
Along every sequence of finite intersections with $a\in I$ and
$e\to0$, we have $D-A\to0$ and $t\to0$. The same conclusions hold
if $\voldef(K,a)\to0$.
\end{lemma}

\begin{proof}
Since $a\le D+Dx\le2D$, we have $D\ge\alpha/2$. Also $x\ge1-\beta$.
By \eqref{eq:global}, vanishing volume deficit implies $e\to0$.

First return to the coordinates of Lemma~\ref{lem:contacts}.
From any subsequence extract a further subsequence on which
$D\to D_0\in[\alpha/2,\beta]$, the number of selected directions is
fixed, and the directions and their convex coefficients representing
zero converge. The limiting directions still have zero in their
convex hull. Write $m_0(w)$ for the maximum of their scalar products
with $w$. The functions $m$ converge uniformly to $m_0$. Since the
outer terms of \eqref{eq:chain} differ by $e\to0$, continuity gives
\[
 \E G(m_0)=\int_0^1 G(s)\,ds,\qquad
 G(s)=f_{B_{D_0}}(R_{D_0}(s)).
\]
Suppose there were at least three distinct limiting directions.
For $s<1$ sufficiently close to $1$, the caps about the distinct
directions defined by scalar product at least $s$ are disjoint.
Each has probability $(1-s)/2$, so $\Prob(m_0\ge s)>1-s$ on this
interval. The cell argument in Lemma~\ref{lem:contacts} gives the
weak inequality for every $s$. As $D_0>0$, we have $G'<0$ and
\eqref{eq:mean} would be strict. Thus there are exactly two distinct
limiting directions, necessarily antipodal. The corresponding centers
have separation $2D-o(1)$. Since this conclusion holds on a further
subsequence of every subsequence, $D-A\to0$.

In the midpoint coordinates let $p$ be the center of the smallest
enclosing ball of $C$. Averaging the squared distances to $\pm Ae_3$
gives $|p|^2+A^2\le D^2$. It follows that
\[
 \max_{c\in C}|c|\le D+|p|=A+o(1).
\]
In particular, the origin is eventually interior to $K$ and
$\rho\ge(1-\beta)/2$. Write $R=R_A(|w_3|)$. We have $\rho\le R$
and $1-|c|^2\ge B_A-o(1)$ uniformly in $c$. Since $f_U$ decreases
in $U$ with bounded derivative on this range,
$f_{1-|c|^2}(\rho)\le f_{B_A}(\rho)+o(1)$. Applying
\eqref{eq:densities} in these coordinates gives
\[
 0\le \E\bigl(f_{B_A}(R)-f_{B_A}(\rho)\bigr)
 \le a-A+o(1)\longrightarrow0.
\]
The derivatives $f'_{B_A}$ are uniformly positive on the radial
range. Hence $\E(R-\rho)\to0$. The common Lipschitz bound for the
radii implies $\sup(R-\rho)\to0$, since a gap bounded below at one
point would persist at half that size on a cap of uniformly positive
area. Every point of $L_A$ is therefore within $o(1)$ of $K$ along
its ray, and hence at distance at most $1+o(1)$ from every defining
center. This proves $t\to0$.
\end{proof}

\section{Estimates near the containing lens}\label{sec:local}

Keep the midpoint coordinates and the parameter $t$ of \eqref{eq:t}.
Fix a compact interval
$J\subset(0,1)$ with $A\in J$. In this section $k,M$ denote positive
lower and upper constants, respectively, depending only on $J$.
Their values may change from line to line. All smallness requirements
on $t$ depend only on $J$. We now use the notation
\[
 B=B_A,\qquad b=b_A,\qquad R(w)=R_A(|w_3|).
\]
For a center $c=(v,z)\in\R^2\times\R$ put
\[
 p_c=|v|,\qquad g_c=A^2-|c|^2,\qquad g_{c,+}=\max\{g_c,0\}.
\]

\begin{lemma}[Geometry of the rim]\label{lem:rim}
For every $c=(v,z)\in C$ one has
\begin{equation}\label{eq:rim}
 |z|\le A,\qquad t=\max_{c\in C}(2bp_c-g_c),\qquad
 p_c\le\frac{t+g_{c,+}}{2b},\qquad g_c\ge-Mt^2.
\end{equation}
For $t$ sufficiently small, $0\in\operatorname{int}K$ and the radial
gap $\delta=R-\rho$ satisfies
\begin{equation}\label{eq:distance}
 0\le\delta\le Mt,\qquad 0\le u:=a-A\le Mt,\qquad d_a(K)\le Mt.
\end{equation}
\end{lemma}

\begin{proof}
The distances from $c$ to the chosen pair give
$p_c^2+(A+|z|)^2\le4A^2$, hence $|z|\le A$. For $q=(q',q_3)\in L_A$
we have $|q|^2+2A|q_3|\le B$. Therefore
\[
 |q-c|^2-1
 \le -g_c+2p_c|q'|-2(A-|z|)|q_3|
 \le -g_c+2bp_c.
\]
Equality holds at the rim point with $q'$ opposite $v$, and at every
rim point if $v=0$. This proves the formula for $t$ and the bound on
$p_c$. If $g_c<0$, then $p_c\le t/(2b)$ and $-g_c\le p_c^2$.
This proves the last estimate in \eqref{eq:rim}.

In particular, $|c|^2\le A^2+Mt^2$ for all centers. For small $t$
the origin lies in the interior and $\rho\ge k>0$.
Taking any active $c$ at $w$ and subtracting $|\rho w-c|^2=1$ gives
\begin{equation}\label{eq:radialgap}
 0\le |Rw-c|^2-1
 =\delta(w)(R+\rho-2c\cdot w)\le t.
\end{equation}
The factor multiplying $\delta$ is at least
$2(\rho-c\cdot w)\ge2\sqrt{1-|c|^2}\ge k$. Thus $\delta\le Mt$.
Since $R\ge1-A$, after increasing $M$ we get
$(1-Mt)L_A\subset K\subset L_A$. Area monotonicity and homogeneity
give $0\le a-A\le Mt$. For small $t$, both parameters now lie in
a compact subinterval of $(0,1)$ depending only on $J$. The radial
bound and Lipschitz continuity of the lens family give
$d_a(K)\le \dH(K,L_A)+\dH(L_A,L_a)\le Mt$.
\end{proof}

\subsection{Cancellation of the area and volume losses}

By \eqref{eq:lens}, the derivative of lens volume with respect to
lens area at $L_A$ is $B/2$. Multiplying the loss of area by this
factor before subtracting the loss of volume leads to the integral
\begin{equation}\label{eq:Q}
 Q=\int_{\sph}\bigl(|w_3|\delta(w)+g_{c(w),+}\bigr)\,d\omega.
\end{equation}
Here and below we use the Borel choice of active center from
Section~\ref{sec:prelim}.

\begin{lemma}\label{lem:cancel}
For $t$ sufficiently small,
\begin{equation}\label{eq:cancel}
 \voldef(K,a)\ge k Q-Mt^2.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:increment} and $S(L_A)-S(K)=4\pi u$,
\begin{align*}
 \voldef(K,a)
 &=\frac B2\bigl(S(L_A)-S(K)\bigr)-\bigl(V(L_A)-V(K)\bigr)\\
 &\quad -4\pi\left(\frac{Au^2}{2}+\frac{u^3}{6}\right).
\end{align*}
The last line has absolute value at most $Mt^2$ by \eqref{eq:distance}.
By \eqref{eq:densities} the integrand of the first line at $w$, with
$c=c(w)$, is
\[
 \int_\rho^R\left(\frac B2 f'_B(y)-y^2\right)\,dy
 +\frac B2\bigl(f_B(\rho)-f_{B+g_c}(\rho)\bigr).
\]
For $k\le\rho\le y\le R\le b$, the derivative formula in the proof
of Lemma~\ref{lem:global} yields
\[
 \frac B2 f'_B(y)-y^2
 =\frac{y^2(B-y^2)(y^2+2B)}{(y^2+B)^2}
 \ge k(B-R^2)=2kAR|w_3|.
\]
The integral in $y$ therefore controls $|w_3|\delta(w)$ from below
up to a uniform positive factor. For the other term we have
\[
 f_B(\rho)-f_{B+g_c}(\rho)
 =\frac{2\rho^3 g_c}{(\rho^2+B)(\rho^2+B+g_c)}.
\]
The coefficient of $g_c$ is bounded above and below by positive
constants, and $g_c\ge-Mt^2$ by \eqref{eq:rim}. Integration gives
\eqref{eq:cancel}.
\end{proof}

\subsection{Propagation along meridians}

By Lemma~\ref{lem:rim}, the largest violation occurs on the rim,
where the weight $|w_3|$ in \eqref{eq:Q} vanishes.
The next lemma uses the second term of
$Q$ to control the rate at which the radial gap can decrease away
from the equator.

\begin{lemma}[Meridian estimate]\label{lem:meridian}
For all sufficiently small $t>0$ one has
\begin{equation}\label{eq:meridian}
 Q\ge k t^{3/2}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{An arc with a large radial gap.}
Choose $c_*=(v_*,z_*)$ attaining the maximum in \eqref{eq:rim}.
We have $p_{c_*}>0$, since $v_*=0$ would give $g_{c_*}\ge0$.
Let $\xi(\theta)\in\R^2$ be the horizontal unit vector of longitude
$\theta$ measured from $-v_*/p_{c_*}$. At $b(\xi(\theta),0)$ the
violation of the ball with center $c_*$ is
\[
 t-2bp_{c_*}(1-\cos\theta)\ge t-bp_{c_*}\theta^2.
\]
Since $bp_{c_*}\le1$, the violation is at least $t/2$ throughout
$|\theta|\le\sqrt{t/2}$. Along the ray in direction $w=(\xi(\theta),0)$
the function $y\mapsto |yw-c_*|^2-1$ is nonpositive at $y=\rho(w)$
and its derivative has absolute value at most $4$ up to $y=b$.
Consequently,
\begin{equation}\label{eq:equator}
 \delta((\xi(\theta),0))\ge k_0t
 \quad\text{for }|\theta|\le\sqrt{t/2},\qquad k_0=\tfrac18.
\end{equation}

\emph{Choice of hemisphere.}
Fix one such $\xi=\xi(\theta)$. Take a center $c_0=(v_0,z_0)$
active at $(\xi,0)$ and choose $\sigma\in\{1,-1\}$ with
$\sigma z_0\le0$. On the corresponding half meridian put
\[
 w(s)=(\sqrt{1-s^2}\,\xi,\sigma s),\qquad
 q_c(s)=c\cdot w(s),\qquad r_c(s)=H(q_c(s),1-|c|^2).
\]
We claim that there is a uniform $s_0\in(0,1/2]$ such that every
center $c=(v,z)$ active at $w(s)$ with $0<s\le s_0$ satisfies
$\sigma z\le A/2$. Indeed, for $0\le s\le1/2$,
\[
 q'_c(s)=\sigma z-\frac{s\,v\cdot\xi}{\sqrt{1-s^2}},\qquad
 |q'_c(s)-\sigma z|\le2s.
\]
By \eqref{eq:rim}, $1-|c|^2\ge k$ for small $t$. Thus
$H_q(q,U)=1+q/\sqrt{q^2+U}$ lies between a uniform positive constant
and $2$ for the arguments in use. If $\sigma z>A/2$, then for a
uniformly small $s_0$ we have $q'_c\ge A/4$ and $r'_c\ge k_1>0$
on $[0,s_0]$. On the other hand $q'_{c_0}\le2s$, so
$r'_{c_0}\le4s$. Reduce $s_0$ so that $4s_0<k_1$. Since
$r_c(0)\ge r_{c_0}(0)$, we get $r_c(s)>r_{c_0}(s)$ on $(0,s_0]$.
This proves the claim.

\emph{A bound for the derivative.}
For each active center on the chosen interval, $A-\sigma z\ge A/2$.
Hence \eqref{eq:rim} and $p_c^2\le p_c$ give
\begin{equation}\label{eq:axial}
 0\le A+\sigma z=\frac{g_c+p_c^2}{A-\sigma z}
 \le M(g_{c,+}+t),\qquad p_c+|g_c|\le M(g_{c,+}+t).
\end{equation}
The lens radius on this meridian is $R_A(s)=H(-As,B)$, corresponding
to the center $-\sigma Ae_3$. Using \eqref{eq:axial} in the formulas
for $q_c$ and $q'_c$ gives
\[
 |q_c(s)+As|+|q'_c(s)+A|+\bigl|(1-|c|^2)-B\bigr|
 \le M(g_{c,+}+t).
\]
The first derivatives of $H_q$ are bounded for $|q|\le1$ and
$k\le U\le1$. Comparing
$r'_c=H_q(q_c,1-|c|^2)q'_c$ with $R'_A=-A H_q(-As,B)$ thus bounds
$|r'_c-R'_A|$ by $M(g_{c,+}+t)$ at every point of activity.

Write $\delta_\sigma(s)=R_A(s)-\rho(w(s))$. This function is
Lipschitz on $[0,s_0]$. Wherever the minimum of the differentiable
functions $r_c$ is differentiable in the interior, its derivative
equals the derivative of every active $r_c$. Indeed, the difference
between each such $r_c$ and the minimum has a local minimum of zero
there. Thus for a uniform $M_0>0$,
\begin{equation}\label{eq:derivative}
 |\delta_\sigma'(s)|\le M_0\bigl(g_{c(w(s)),+}+t\bigr)
 \quad\text{for almost every }s\in(0,s_0).
\end{equation}
This estimate is independent of the number of changes of active ball.

\emph{Integration.}
Fix $0<\eta\le s_0$ with $M_0\eta\le k_0/4$. If
$\delta_\sigma(s)\ge k_0t/2$ throughout $[0,\eta]$, then
\[
 \int_0^\eta s\,\delta_\sigma(s)\,ds\ge k_0t\eta^2/4.
\]
Otherwise \eqref{eq:equator}, absolute continuity and
\eqref{eq:derivative} imply
\[
 \frac{k_0t}{2}\le M_0\int_0^\eta g_{c(w(s)),+}\,ds+M_0\eta t,
 \qquad
 \int_0^\eta g_{c(w(s)),+}\,ds\ge\frac{k_0t}{4M_0}.
\]
In either case, writing $F(w)=|w_3|\delta(w)+g_{c(w),+}$, we obtain
\[
 \sum_{\tau=\pm1}\int_0^\eta
 F\bigl((\sqrt{1-s^2}\,\xi(\theta),\tau s)\bigr)\,ds
 \ge \min\left\{\frac{k_0\eta^2}{4},\frac{k_0}{4M_0}\right\}t.
\]
One sign suffices for the bound and the other contributes a
nonnegative integral. Summing both signs makes the left side
measurable in $\theta$ by the Borel choice of $c(w)$, independently
of how the hemisphere was chosen. Since $d\omega=ds\,d\theta$ on
each hemisphere, integration over the arc of angular length
$\sqrt{2t}$ gives \eqref{eq:meridian}.
\end{proof}

\subsection{Both local deficits}
Combining Lemmas~\ref{lem:cancel} and~\ref{lem:meridian}, we can
absorb the $Mt^2$ error by decreasing the threshold for $t$. This
gives
\begin{equation}\label{eq:localvol}
 \voldef(K,a)\ge k t^{3/2}.
\end{equation}
Since $K\subset L_A$, \eqref{eq:increment} also gives
$\voldef(K,a)\le V(L_A)-V(L_a)\le2\pi u$. On the other hand,
\eqref{eq:rim} gives $D\le\max_{c\in C}|c|\le A+Mt^2$, using
$\inf J>0$. Thus after a further uniform decrease of the threshold,
\begin{equation}\label{eq:localrad}
 \raddef(K,a)=a-D\ge u-Mt^2\ge k t^{3/2}.
\end{equation}
If $t=0$, then every defining ball contains $L_A$, so $K=L_A$
and $a=A$. Both estimates hold in this case as well.

\section{Completion of the stability inequalities}\label{sec:finish}

\begin{proof}[Proof of \eqref{eq:main} for finite intersections]
Take $J=[\alpha/2,(1+\beta)/2]$. By Lemma~\ref{lem:localize} there
is $\varepsilon_I>0$ such that $e<\varepsilon_I$ ensures $A\in J$
and $t$ below all thresholds in Section~\ref{sec:local}. Otherwise
a sequence with $e\to0$ violating one of these conditions would
contradict $t\to0$ and $a-A=e+D-A\to0$. In this range,
\eqref{eq:distance}, \eqref{eq:localvol} and \eqref{eq:localrad}
give \eqref{eq:main}.

If $e\ge\varepsilon_I$, then $\raddef(K,a)\ge\varepsilon_I$ and
\eqref{eq:global} yields
\[
 \voldef(K,a)\ge\frac{4\pi}{3}(1-\beta)\varepsilon_I^2.
\]
We always have $d_a(K)\le2$, since after placing a defining center
at the origin both $K$ and $L_a$ lie in $B(0,1)$. Reducing $c_I$
if necessary proves both inequalities in this range.
\end{proof}

\begin{proof}[Passage to arbitrary intersections]
Taking the closure of the set of defining centers preserves $K$ by
continuity. This closure is compact, since every center lies within
distance one of any fixed point of $K$. Choose a countable dense
sequence of centers and let $K_n$ be the intersection of the first
$n$ balls. Then $K_n$ decreases to $K$ and
$\varepsilon_n=\dH(K_n,K)\to0$. Indeed, points of $K_n$ staying a
positive distance from $K$ along a subsequence would have a limit
point in every $K_m$ by compactness of $K_1$.

Translate all bodies so that $B(0,r_0)\subset K$ for some $r_0>0$.
Convexity gives the inclusions
\[
 K\subset K_n\subset K+B(0,\varepsilon_n)
 \subset (1+\varepsilon_n/r_0)K,
\]
where $+$ denotes Minkowski addition. Monotonicity and homogeneity
give convergence of surface areas, volumes and inradii. Put
$a_n=1-S(K_n)/(4\pi)$. Then $a_n\to a$, so eventually
$a_n\in[\alpha/2,(1+\beta)/2]$. The triangle inequality and
isometry invariance yield
\[
 |d_{a_n}(K_n)-d_a(K)|\le \varepsilon_n+\dH(L_{a_n},L_a)\to0.
\]
Apply the finite result on this enlarged compact interval and pass
to the limit using \eqref{eq:lens}. The resulting constant depends
only on $I$.
\end{proof}

\section{Sharpness with three balls}\label{sec:sharp}

We prove \eqref{eq:sharp}. The third ball will cut a short arc from
the rim of a lens. The area lost in the cut determines how far the
lens parameter must move to restore the prescribed area.

\subsection{The cut}
Let $J=[\alpha/2,(1+\beta)/2]$. For $A\in J$ and small $h>0$ put
\begin{equation}\label{eq:example}
 b=\sqrt{1-A^2},\qquad d=1-b+h,\qquad
 K(A,h)=L_A\cap B(-de_1,1).
\end{equation}
All constants and smallness thresholds below are uniform for $A\in J$.
Since $1-b<A$ for $0<A<1$, compactness gives $0<k\le d<A$
and $A^2-d^2\ge k>0$ for small $h$. In particular,
$B(0,1-A)\subset K(A,h)$. The pair $\pm Ae_3$ realizes the diameter
of the three centers, as $A^2+d^2<4A^2$. The least enclosing
radius is $A$, since the ball about the origin of this radius
contains all centers and the pair forces this radius. By
\eqref{eq:rim} the maximum violation occurs at $be_1$ and equals
\[
 t=(b+d)^2-1=2h+h^2.
\]

We show that
\begin{equation}\label{eq:losses}
 \begin{aligned}
 S(L_A)-S(K(A,h))&\asymp_I h^{3/2},\\
 0\le V(L_A)-V(K(A,h))&\le M h^{5/2}.
 \end{aligned}
\end{equation}
Write $s=|w_3|$, $w_1=\sqrt{1-s^2}\cos\theta$ with
$-\pi\le\theta\le\pi$, and $R=R_A(s)$. By $R^2+2ARs=b^2$ the
violation at $Rw$ is
\begin{equation}\label{eq:cut}
 F=|Rw+de_1|^2-1
 =t-2ARs-2d\bigl(b-R\sqrt{1-s^2}\cos\theta\bigr).
\end{equation}
Since the origin lies inside the third ball, the directions where
the radial function strictly decreases are exactly those with $F>0$.
Both subtracted terms in \eqref{eq:cut} are nonnegative. As $AR\ge k$,
a cut requires $s\le Mh$. For these $s$ we have
$R\sqrt{1-s^2}\ge k$ and
\[
 b-R\sqrt{1-s^2}\cos\theta
 \ge R\sqrt{1-s^2}(1-\cos\theta)\ge k\theta^2,
\]
where $1-\cos\theta\ge2\theta^2/\pi^2$. Hence $|\theta|\le M\sqrt h$.
Conversely,
\[
 b-R=\frac{2ARs}{b+R}\le Ms,\qquad
 1-\sqrt{1-s^2}\le s^2,\qquad 1-\cos\theta\le\theta^2/2.
\]
It follows that $F\ge2h-M(s+\theta^2)$. For a sufficiently small
fixed $k>0$, the rectangle $0\le s\le kh$, $|\theta|\le k\sqrt h$
lies in $\{F>0\}$. In the coordinates $s,\theta$ on each hemisphere,
these two rectangles bounding the cut give
\[
 \int_{\{F>0\}}d\omega\asymp_I h^{3/2}.
\]

On $\{F>0\}$ the third center is active. Writing $\rho$ for the
radius of $K(A,h)$, the surface density loss there satisfies
\[
 f_{1-A^2}(R)-f_{1-d^2}(\rho)
 \ge f_{1-A^2}(\rho)-f_{1-d^2}(\rho)\ge k.
\]
The last step follows from the density difference computed in
Lemma~\ref{lem:cancel}, since $A^2-d^2\ge k$ and $\rho\ge1-A$.
This loss is also bounded above by a constant. The volume density
loss $(R^3-\rho^3)/3$ is at most $Mh$ by \eqref{eq:radialgap}.
Both losses vanish almost everywhere outside the cut. Integrating
in \eqref{eq:densities} proves \eqref{eq:losses}.

\subsection{Restoring the prescribed area}
For each fixed small $h$, $S(K(A,h))$ is continuous in $A\in J$.
Indeed, each of the three radii is continuous in $A$, and for any
given $A$ the active index is unique in almost every direction.
At such a direction the index remains unchanged for parameters
sufficiently close to $A$. The densities are uniformly bounded, so
continuity follows from \eqref{eq:densities} by dominated convergence.

For $a\in I$, \eqref{eq:losses} gives $S(K(a,h))<4\pi(1-a)$.
At $A=a-h\in J$ we have
\[
 S(K(a-h,h))\ge4\pi(1-a)+4\pi h-Mh^{3/2}>4\pi(1-a).
\]
Choose $A_h\in(a-h,a)$ by continuity so that $K_h=K(A_h,h)$ has
area $4\pi(1-a)$. Then
\[
 4\pi(a-A_h)=S(L_{A_h})-S(K_h)\asymp_I h^{3/2}.
\]
As the least enclosing radius of the centers is $A_h$, we have
$\raddef(K_h,a)=a-A_h$. Moreover, \eqref{eq:increment} gives
$V(L_{A_h})-V(L_a)\asymp_I a-A_h$ because $1-A_h^2$ stays bounded
away from zero. The volume removed from $L_{A_h}$ is at most
$Mh^{5/2}$ by \eqref{eq:losses}. Subtracting it gives
$\voldef(K_h,a)\asymp_I h^{3/2}$.

\subsection{Distance from every congruent lens}
The upper estimate $d_a(K_h)\le Mh$ follows from \eqref{eq:distance}.
To get a lower estimate uniform over isometries, we use the central
symmetry of every lens. For a compact nonempty set $E$ define its
support function and its odd part by
\[
 H_E(w)=\max_{q\in E}q\cdot w,\qquad
 P_E(w)=\frac{H_E(w)-H_E(-w)}{2}.
\]
For unit $w$, $|H_E(w)-H_{E'}(w)|\le\dH(E,E')$ by the definition
of Hausdorff distance, and the same bound holds for $P_E-P_{E'}$.
If $E$ is centrally symmetric about $y$, reflection in $y$ gives
$P_E(w)=y\cdot w$.

Take $A=A_h$ and $b,d$ as in \eqref{eq:example}. The third ball
bounds the first coordinate above by $1-d=b-h$, and $(b-h)e_1$
belongs to $K_h$. The opposite point $-be_1$ remains in $K_h$,
since $(b-d)^2<1$. Thus $P_{K_h}(e_1)=-h/2$. Now put
$w_\pm=(e_1\pm e_2)/\sqrt2$. All four rim points
$\pm bw_+$ and $\pm bw_-$ remain, since their violations are at most
\[
 t-2db(1-1/\sqrt2)<0
\]
for uniformly small $h$. They realize the support values $b$ in
their respective directions because $L_A\subset B(0,b)$. Hence
$P_{K_h}(w_+)=P_{K_h}(w_-)=0$.

For any isometry $g$ let $y$ be the center of $gL_a$ and set
$\varepsilon=\dH(K_h,gL_a)$. The three odd support values give
\[
 |y\cdot w_\pm|\le\varepsilon,\qquad
 |y\cdot e_1+h/2|\le\varepsilon.
\]
Since $e_1=(w_++w_-)/\sqrt2$, it follows that
$h/2\le(1+\sqrt2)\varepsilon$. Taking the infimum over $g$ yields
\[
 \frac{h}{2(1+\sqrt2)}\le d_a(K_h)\le Mh.
\]
This completes \eqref{eq:sharp}. For either deficit $\Delta_h$ and
any $p<3/2$, the quotient $\Delta_h/d_a(K_h)^p$ tends to zero as
$h\downarrow0$, uniformly for $a\in I$. This proves the optimality
assertion of Theorem~\ref{thm:main}.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}